\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=0.98in,top=0.9in,bottom=0.91in,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,tabularx,array,enumitem}
\usepackage{tikz,xcolor,graphicx,caption,fancyhdr,needspace,placeins}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163746}
\definecolor{accent}{HTML}{166E6E}
\definecolor{rust}{HTML}{A54E36}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=accent,urlcolor=accent,bookmarksnumbered=true,pdfborder={0 0 0}]{hyperref}
\hypersetup{pdftitle={Rainbow coordinate cubes and sharp bounds for lattice tiles},pdfsubject={Proposed proofs in measurable combinatorics},pdfauthor={Proofs and People project draft}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt}
\begin{document}
\thispagestyle{plain}
{\color{accent}\sffamily\small\bfseries PROOFS \& PEOPLE\enspace /\enspace PROPOSED PROOF}\par
\vspace{.6em}
{\color{ink}\raggedright\fontsize{24}{27}\selectfont\bfseries Rainbow coordinate cubes and sharp bounds for lattice tiles\par}
\vspace{.4em}
{\small 23 November 2026}\par
\vspace{.55em}\hrule\vspace{.65em}
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000043}{\underline{Proofs and People project P000043}} to join the team or volunteer to coordinate it.\par}\medskip

For each binary matroid we construct a free ergodic $\mathbb Z^d$-action whose coordinate cubes admit perfect measurable rainbow colourings exactly on the independent sets. The corresponding king graphs have measurable chromatic number $2^k$ or $2^k+1$ in dimension $k$. A single Borel colouring can be perfect on every codimension-one coordinate grid although the full grid has no perfect measurable colouring, answering Berlow and Hou's Question~5.3 \cite{BH}. Larger boxes realize arbitrary hereditary families. For tiles that are transversals of a finite-index sublattice we obtain sharp universal Borel colouring bounds.\par

\section{Perfect colourings of coordinate cubes}\label{sec:cubes}
\begingroup

\newcommand{\F}{\mathbb F_2}

\newcommand{\Z}{\mathbb Z}

\newcommand{\T}{\mathbb R/\mathbb Z}

\newcommand{\G}{\mathcal G}

\newcommand{\CI}{C_I}

Let $T_1,\ldots,T_d$ generate a free Borel action of $\Z^d$. For a nonempty $I\subseteq[d]$, an \emph{$I$-cube} at $x$ consists of the points
\[
  \CI(x)=\left\{\prod_{i\in I} T_i^{\epsilon_i}x:
                         \epsilon\in\{0,1\}^I\right\}.
\]
A $k$-polychromatic colouring assigns $k$ colours to the points of the action so that every cube under consideration contains every colour. Call it \emph{perfect} for $I$ if $k=2^{|I|}$. For a measure-preserving action we allow a measurable colouring to satisfy its constraints almost everywhere. Since there are countably many translates, the constraints then hold everywhere on an invariant conull set.

Berlow and Hou~\cite[Theorems~1.1 and 4.5]{BH} prove that every free Borel $\Z^d$-action admits a $(2^d-1)$-polychromatic colouring of its $d$-cubes. A perfect Borel colouring implies the existence of a proper Borel $2$-colouring of each coordinate subaction. Their Question~5.3 asks whether the converse can fail for $d\ge 3$.

\begin{theorem}\label{cubes:thm:main}
Let $a_1,\ldots,a_d$ span a finite vector space $V$ over $\F$. There is a free ergodic probability-preserving Borel $\Z^d$-action such that for every nonempty $I\subseteq[d]$ the following are equivalent.
\begin{enumerate}
\item The vectors $(a_i)_{i\in I}$ are linearly independent.
\item There is a perfect Borel colouring of the $I$-cubes.
\item There is a perfect measurable colouring of the $I$-cubes.
\end{enumerate}
The Borel and measurable polychromatic numbers of the $I$-cubes are consequently $2^{|I|}$ in the independent case and $2^{|I|}-1$ in the dependent case.
\end{theorem}

A binary matroid is specified by a list of vectors over $\F$, with the linearly independent sublists as its independent sets. Thus Theorem~\ref{cubes:thm:main} gives a simultaneous realization of all coordinate-subgrid tests for every binary matroid.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (u0) at (0,0);\coordinate (u1) at (2.30,0);
\coordinate (u2) at (0,1.95);\coordinate (u3) at (2.30,1.95);
\coordinate (u4) at (.90,.65);\coordinate (u5) at (3.20,.65);
\coordinate (u6) at (.90,2.60);\coordinate (u7) at (3.20,2.60);
\draw[black!46,dashed] (u4)--(u0) (u4)--(u6) (u4)--(u5);
\draw[ink,thick] (u0)--(u1)--(u3)--(u2)--cycle (u1)--(u5)--(u7)--(u3) (u2)--(u6)--(u7);
\foreach \v/\col/\letter in {0/ink/A,1/rust/B,2/accent/C,3/violet/D,4/violet/D,5/accent/C,6/rust/B,7/ink/A}{
\node[fill=\col,draw=white,line width=.55pt,circle,minimum size=5.1mm,inner sep=0pt,text=white,font=\scriptsize\bfseries] at (u\v) {\letter};}
\node[anchor=west,text width=5.4cm,align=left] at (4.05,1.31) {The three coordinate steps add $e_1$, $e_2$ and $e_1+e_2$ in $\mathbb F_2^2$. Their sum vanishes, so opposite corners receive the same letter. Each square face uses all four letters.};
\end{tikzpicture}
\caption{The rank-two binary matroid on three elements. The finite coordinate supplies a common perfect colouring of the three kinds of square face. The circle factor in the construction below prevents a measurable eight-colouring that is rainbow on every three-cube.}
\label{fig:binarycube}
\end{figure}

\section{Construction and proof of the binary-matroid theorem}

Choose $\alpha_1,\ldots,\alpha_d\in\mathbb R$ such that $1,\alpha_1,\ldots,\alpha_d$ are linearly independent over $\mathbb Q$. Equip $X=(\T)\times V$ with Lebesgue measure times uniform probability and set
\[
             T_i(t,v)=(t+\alpha_i,v+a_i).
\]
The circle coordinates make the action free. Each $T_i^2$ acts on every circle fibre as an irrational rotation. A measurable invariant set therefore has measure zero or one on each fibre. Since the $a_i$ generate $V$, the values on all fibres agree, proving ergodicity.

\begin{lemma}\label{cubes:lem:descent}
Let $I\ne\varnothing$. If $f\in L^2(X)$ and $\sum_{y\in \CI(x)} f(y)$ depends only on the finite coordinate of $x$ almost everywhere, then $f$ itself depends only on that coordinate almost everywhere.
\end{lemma}

\begin{proof}
Write $U_i f=f\circ T_i$ and let $P$ average a function over its circle coordinate. The cube sum is $\prod_{i\in I}(1+U_i)f$. Each $U_i$ commutes with $P$. The hypothesis therefore gives
\[
               \prod_{i\in I}(1+U_i)(f-Pf)=0 .
\]
Each $1+U_i$ preserves $\ker P$ and is injective there. Indeed, if $U_i h=-h$, then $U_i^2 h=h$. Irrational rotation on every circle fibre forces $h$ to be constant almost everywhere on that fibre. If $Ph=0$, all these constants vanish. The product is thus injective on $\ker P$, which yields $f=Pf$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cubes:thm:main}]
If the $a_i$ for $i\in I$ are independent, extend the map $a_i\mapsto e_i$ linearly to a map $L:V\longrightarrow\F^I$. The Borel colouring $(t,v)\mapsto L(v)$ takes all $2^{|I|}$ values on every $I$-cube.

Conversely, for each colour class of a perfect measurable colouring, the sum of its indicator over every $I$-cube equals one almost everywhere. Lemma~\ref{cubes:lem:descent} makes each class measurable with respect to $V$ modulo null sets. Thus the colouring is given almost everywhere by a function of $v$. If the $a_i$ for $i\in I$ are dependent, two distinct subset sums agree. The corresponding two points of almost every $I$-cube receive the same colour, a contradiction.

For the assertion about the polychromatic numbers, apply the universal Borel lower bound of Berlow and Hou~\cite[Theorem~1.1]{BH} to the free coordinate subaction generated by $(T_i)_{i\in I}$.
\end{proof}

\section{Ordinary proper colourings of the king graph}

For $I\subseteq[d]$, the \emph{king graph} $K_I$ joins two distinct points when some $I$-cube contains both. Equivalently, its edges are the moves $\prod_{i\in I}T_i^{\delta_i}$ with $\delta\in\{-1,0,1\}^I\setminus\{0\}$. Each $I$-cube is a clique. Every clique lies in such a cube, since the coordinates of its points differ by at most one in each direction.

\begin{corollary}\label{cubes:cor:king}
For the action in Theorem~\ref{cubes:thm:main}, let $q=2^{|I|}$. Then
\[
  \chi_{\rm meas}(K_I)=\chi_{\rm Borel}(K_I)=
  \begin{cases}q&\text{if $(a_i)_{i\in I}$ is independent},\\
                q+1&\text{otherwise}.\end{cases}
\]
\end{corollary}

\begin{proof}
A proper $q$-colouring is the same as a perfect colouring of the $I$-cubes. It suffices to give a proper Borel $(q+1)$-colouring. Write $I=\{i_1,\ldots,i_k\}$ and choose $\epsilon>0$ with $1/q-k\epsilon>1/(q+1)$. By Kronecker's approximation theorem there is an integer $n$ such that each $n\alpha_{i_j}$ is within $\epsilon$ modulo one of $2^{j-1}/q$. For each nonzero $\delta\in\{-1,0,1\}^k$ the integer $\sum_{j=1}^k \delta_j 2^{j-1}$ is nonzero, as its largest nonzero term dominates all earlier terms, and its absolute value is at most $q-1$. Therefore the circular distance between $nt$ and $nt'$ is greater than $1/(q+1)$ whenever $(t,v)$ and $(t',v')$ are adjacent. Partitioning the circle of $nt$ into $q+1$ equal half-open arcs gives the claimed colouring.
\end{proof}

More precisely, for every real $s>q$ the same proof gives a Borel map to the unit circle under which adjacent vertices have circular distance at least $1/s$. The $q$-clique forces $s\ge q$. At $s=q$, rounding into $q$ equal half-open arcs gives a proper $q$-colouring. Conversely, a proper $q$-colouring maps to the $q$ equally spaced points. Thus the measurable circular chromatic infimum is always $q$, and its attainment detects precisely the independent sets.

\section{Every proper coordinate grid can pass}

\begin{corollary}\label{cubes:cor:proper}
For every $d\ge 2$ there is a free ergodic $\Z^d$-action with a single Borel $2^{d-1}$-colouring which is perfect on every codimension-one coordinate subgrid. Every proper coordinate subgrid admits its own perfect Borel colouring. There is no perfect measurable colouring of the full $d$-cubes.
\end{corollary}

\begin{proof}
Take $V=\F^d/\langle (1,\ldots,1)\rangle$ and let $a_i$ be the image of the $i$th standard basis vector. Every $d-1$ of the $a_i$ form a basis. Consequently the finite-coordinate map $(t,v)\mapsto v$ is bijective on each codimension-one cube, independently of its direction. Apply Theorem~\ref{cubes:thm:main} to every smaller coordinate set and to the full dependent set.
\end{proof}

In dimension three take $V=\F^2$ and use the three translations $(1,0),(0,1),(1,1)$. On a square in any of the three coordinate planes the four vertices have four distinct finite coordinates. On each three-dimensional cube every finite coordinate occurs twice, at opposite vertices. Lemma~\ref{cubes:lem:descent} shows that even a measurable colouring using the circle coordinate cannot turn the eight vertices into eight different colours on almost every cube. The cube polychromatic number is seven, and the ordinary measurable chromatic number of the three-dimensional king graph is nine. Corollary~\ref{cubes:cor:proper} in particular answers Question~5.3 of Berlow and Hou affirmatively.

\section{Larger boxes realize arbitrary hereditary families}

The prime factors of the side length can encode separate obstructions. For $m\ge2$ put
\[
 B_{m,I}(x)=\left\{\prod_{i\in I} T_i^{t_i}x:0\le t_i<m\right\}.
\]
Here perfection means that a colouring with $m^{|I|}$ colours is bijective on every such box.

\begin{theorem}
For every hereditary family $\mathcal H\subseteq 2^{[d]}$ containing $\varnothing$, there are a single squarefree $m\ge2$ and a free ergodic probability-preserving $\Z^d$-action for which the following hold. Each nonempty $I\in\mathcal H$ admits a perfect Borel colouring of its $B_{m,I}$-boxes, and each $I\notin\mathcal H$ admits no perfect measurable colouring.
\end{theorem}

\begin{proof}
For each minimal nonmember $S$ choose a different prime $p_S$ and set
\[
 V_{p_S}=\mathbb F_{p_S}^d/\langle {\textstyle\sum_{i\in S}}e_i\rangle .
\]
Take $m=\prod_S p_S$ and $V=\prod_S V_{p_S}$. If there are no nonmembers, use $m=2$ and $V=\F^d$ instead. Let $a_i$ be the image of $e_i$ in each factor, assembled into a vector of $V$. Use the same circle translations as before and let $T_i$ add $a_i$ on $V$. Freeness follows from the circle translations. The Chinese remainder theorem lets one prescribe coefficients independently in the prime factors, so the $a_i$ generate $V$. Each $T_i^m$ restricts to an irrational rotation on every circle fibre, giving ergodicity as above.

The proof of Lemma~\ref{cubes:lem:descent} applies with $D_i=1+U_i+\cdots+U_i^{m-1}$ in place of $1+U_i$. Indeed $D_i h=0$ implies $(U_i^m-1)h=0$. Hence a perfect box colouring must depend only on $V$ almost everywhere.

By the Chinese remainder theorem the box offsets form the set $\prod_{p\mid m}\mathbb F_p^I$ before projection to $V$. Projection on the $p_S$-factor is injective on the $I$-coordinates exactly when $S\not\subseteq I$. If some $S\subseteq I$, two distinct offsets in the box therefore agree in all finite coordinates, ruling out a perfect measurable colouring. If $I\in\mathcal H$, all the coordinate maps $\mathbb F_p^I\longrightarrow V_p$ are injective. Choose a linear left inverse in each prime factor. Together they give a Borel colouring with $\prod_{p\mid m}p^{|I|}=m^{|I|}$ colours, perfect on every $B_{m,I}$-box.
\end{proof}

\section{A sharp threshold for lattice tiles}

Berlow and Hou~\cite[Question~5.2]{BH} ask how their bound changes for finite shapes other than unit cubes. Let $F\subset\Z^d$ consist of one representative of each coset of a subgroup $L\le\Z^d$ of index $q=|F|\ge2$. Thus $F+L$ tiles $\Z^d$. In a free action, write $G_F$ for the graph joining two distinct vertices whenever they belong to a common translate of $F$.

\begin{theorem}
Every free Borel $\Z^d$-action admits a Borel $(q-1)$-polychromatic colouring of the translates of $F$ and a proper Borel $(q+1)$-colouring of $G_F$. Both bounds are sharp in the measurable setting. For each $d$, one free ergodic action witnesses sharpness simultaneously for all such $F$.
\end{theorem}

\begin{proof}
We adapt the toast interpolation of Berlow and Hou~\cite[proof of Theorem~3.3]{BH}. Put $Q=\Z^d/L$. In the polychromatic case a template is a surjection from $Q$ onto $q-1$ colours. In the proper case it is an injection from $Q$ into $q+1$ colours. In either case the finite graph of templates, with two adjacent if they differ at a single element of $Q$, is connected. For surjections this is the elementary argument of \cite[Lemma~3.1]{BH}, which uses only the size of the domain. For injections, any two occupied colours can be swapped using the unoccupied colour in three moves, and the spare colour can exchange with any occupied colour in one move. Fix a uniform upper bound $M$ on the lengths of the required paths, padding shorter paths by repetitions.

Write $D=\max_{f,g\in F}\|f-g\|_1$, $w=D+1$, and take $R=(M+2)w$ and $r=3R$. By the Borel toast theorem of Gao, Jackson, Krohne and Seward~\cite{GJKS}, in the form of \cite[Lemma~2.2]{BH}, there is a Borel cover by finite orbit pieces with the following separation property. For any distinct pieces $A,B$, their distance is greater than $r$ or the $r$-neighbourhood of one is contained in the other. Distances are taken in the ordinary coordinate grid. Choose a root in each finite piece $K$ in a Borel manner. Its orbit coordinates modulo $L$ identify each translate of $F$ with $Q$, bijectively. A fixed template, expressed in these coordinates, gives an orbit-wide template $p_K$.

Proceed by induction on piece size. Colour a minimal piece $K$ by $p_K$. For a general piece $K$ retain the existing colouring on its maximal proper subpieces $C$. Their $R$-neighbourhoods are pairwise more than $D$ apart and have distance greater than $D$ from $X\setminus K$. Outside those neighbourhoods use $p_K$. In each collar $B_R(C)\setminus C$, express the two templates $p_C,p_K$ in the orbit coordinates of $K$ and choose the first length-$M$ template path from one to the other in a fixed ordering. At distance $s$ from $C$, use the template with index $\min(M,\lfloor s/w\rfloor)$, indexed from zero. Thus a collar starts with $p_C$, ends with $p_K$, and its shells have width exceeding $D$. These choices are Borel since all pieces and all template paths in a fixed finite quotient are finite.

Inductively the colouring on each piece agrees with its prescribed template throughout its inner boundary layer of width $D$. A translate of $F$ lying within an earlier piece was already handled. Every other translate lying in $K$ uses either a single template or at most two consecutive templates in one collar. This also covers a translate crossing the boundary of a child, by the inner boundary layer invariant. Consecutive templates differ at a single residue of $Q$, and $F$ contains that residue exactly once. Thus the colouring on such a translate agrees in full with one of its two templates and satisfies the constraint. Finally, every translate is contained in some piece. For this, choose a piece containing each of its finitely many vertices. As $r>D$, the selected pieces are pairwise nested. Taking the union of the compatible partial colourings gives the required Borel colouring.

For sharpness, choose $\alpha\in(\mathbb R/\mathbb Z)^d$ so that $1,\alpha_1,\ldots,\alpha_d$ are rationally independent and
\[
 \sum_{g\in F}\exp(2\pi i n g\cdot\alpha)\ne0
 \quad\text{for every finite nonempty $F\subset\Z^d$ and $n\in\Z\setminus\{0\}$.}
\]
Such $\alpha$ form a set of full Haar measure, since each excluded zero set is that of a nonzero trigonometric polynomial, and there are countably many constraints. The circle action by translations $t\mapsto t+g\cdot\alpha$ is free and ergodic. If a colour class of a perfect colouring has indicator $h$, then $\sum_{g\in F}h(t+g\cdot\alpha)=1$. Its nonconstant Fourier coefficients vanish by the choice of $\alpha$, so $h=1/q$ almost everywhere, impossible for an indicator. A proper $q$-colouring of $G_F$ would likewise be perfect because every translate is a $q$-clique.
\end{proof}

For context, a single colour class in a perfect colouring tiles the action by the translates of a finite box. Greb\'ik, Greenfeld, Rozho\v{n} and Tao~\cite[Theorem~1.2 and Remark~4.1]{GGRT} give a general structure theorem for measurable translational tilings by abelian group actions and describe the resulting spectral restrictions. The box factors $\prod_i(1+\cdots+U_i^{m-1})$ permit the elementary descent argument above. The ingredient connecting this obstruction to simultaneous colouring problems is the choice of a finite factor that records the desired coordinate dependencies.

\endgroup

\par\FloatBarrier\Needspace{8\baselineskip}

\par\smallskip\noindent\textit{Provenance.} ChatGPT generated this proposed proof in response to questions posed by Jonathan Noel. The draft is offered for independent mathematical review.


\begin{thebibliography}{99}

\bibitem{BH} K.~Berlow and E.~Hou,
\emph{Borel polychromatic number of grids},
arXiv:2508.18559 (2025).
\url{https://arxiv.org/abs/2508.18559}



\bibitem{GJKS} S.~Gao, S.~Jackson, E.~Krohne and B.~Seward,
\emph{Borel combinatorics of abelian group actions},
arXiv:2401.13866 (2024).
\url{https://arxiv.org/abs/2401.13866}



\bibitem{GGRT} J.~Greb\'ik, R.~Greenfeld, V.~Rozho\v{n} and T.~Tao,
\emph{Measurable tilings by abelian group actions},
Int. Math. Res. Not. IMRN \textbf{2023} (2023), no.~23, 20211--20251.
\url{https://doi.org/10.1093/imrn/rnad048}



\end{thebibliography}
\end{document}